\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Weak and strong cop numbers of metric graphs},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\cb}{\bar B}
\newcommand{\doi}[1]{doi:\href{https://doi.org/#1}{#1}}

\title{Weak and strong cop numbers of metric graphs}
\author{Vamshi Jandhyala}
\date{30 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Mohar defined two cop numbers for a game of cops and robber on a compact geodesic space: $c(X)$, the least number
of cops that can bring their distance to the robber arbitrarily close to zero, and $c_0(X)$, the least number that
can land on him. For metric graphs he asked whether $c(X)<c_0(X)$ can happen, and what the largest cop number of a
metric graph on the complete graph $K_n$ is. We show that $c(X)=c_0(X)$ whenever the distances between vertices are commensurable, for instance when the edge
lengths are. For commensurable edge lengths both numbers equal the ordinary cop number of the graph in which an edge
of length $m$ units is replaced by a path of $6m$ edges. The equality $c(X)=c_0(X)$ holds for every choice of
lengths when the graph has treewidth at most three, because $c_0(X)\le\max(2,\lceil(\mathrm{tw}+1)/2\rceil)$, a
metric form of a bound of Joret, Kami\'nski and Theis. On at most eight vertices $c_0(X)\le3$ for all lengths,
and a weighting of $K_7$ with lengths $100$, $102$ and $101$ needs three cops even for approximate capture. So the
largest cop number over metric graphs on $K_n$ is $2$ for $3\le n\le5$ and $3$ for $n=7,8$. The finite
combinatorics and the inequalities behind these proofs are checked in Lean.

\end{abstract}

\section{Introduction}

In the game of cops and robber on a graph, cops and a robber take turns to move along edges, and the cops win if
one of them lands on the robber \cite{nw,aigner}. Mohar \cite{mohar} studied the game on a compact geodesic space
$X$, played in steps of lengths that the robber chooses. In step $n$ the robber moves a distance at most $\tau(n)$
and announces where he has stopped, and then every cop moves a distance at most $\tau(n)$. The step lengths must
have infinite sum. The cops \emph{win} if the distance from the robber to the nearest cop has infimum zero over the
play, and they \emph{catch} the robber if a cop stands on him at the end of some step. The cop number $c(X)$ is the
least number of cops that can always win, and the strong cop number $c_0(X)$ is the least number that can always
catch, so $c(X)\le c_0(X)$. Does landing exactly on the robber ever cost an extra cop, compared with merely
closing in on him? On spaces of infinite dimension it can cost infinitely many \cite[Proposition~3]{imw}, but for the simplest
spaces with some room to run, graphs whose edges are real segments, the question is open.

A \emph{metric graph} $X(G,\ell)$ is a finite connected graph $G$ in which each edge $e$ is a segment of length
$\ell(e)>0$, with the shortest-path metric. When all lengths are $1$ Mohar showed that
\begin{equation}\label{eq:mohar}
c(G)\le c(X)\le c_0(X)\le c(G)+1
\end{equation}
\cite[Theorem~8]{mohar}, where $c(G)$ is the cop number of the graph. For simple graphs, dividing every edge into the same number of edges never lowers the cop number
(\cite{bi} for an odd number of edges, \cite[Corollary~10]{jkt} in general) and raises it by at most one
\cite[Proposition~11]{jkt}; see also \cite[Lemma~7.1]{gav} and
\cite[Lemmas~5.7 and~5.8]{hosseini}. Both bounds in \eqref{eq:mohar} can be attained. The triangle
is a good example. The graph $K_3$ needs one cop, but on the metric triangle a single cop can never close in on a
robber who keeps to the far side of the circle, and two cops can catch him, so $c(X)=c_0(X)=2$. Mohar asked:

\begin{quote}
\textbf{Problem 1} \cite{mohar}. Is there a metric graph $X=X(G,w)$ such that $c(X)<c_0(X)$? If strict
inequality is possible, how large can $c_0(X)-c(X)$ be?

\textbf{Problem 3} \cite{mohar}. What is the maximum of $c(X(K_n,w))$ taken over all metric graphs based on the
complete graph $K_n$?
\end{quote}

For rational lengths he showed that $c_0(X)\le c(X)+1$ \cite[Proposition~9]{mohar}, by subdividing to unit
lengths and applying \eqref{eq:mohar}. We remove the $+1$, and we compute both numbers.

For a graph $G$ with lengths $\ell(e)=m_e u$, where $u>0$ and each $m_e$ is a positive integer, write $G^{(6)}$ for
the graph obtained by replacing each edge $e$ by a path with $6m_e$ edges.

\begin{theorem}\label{thm:rational}
If all edge lengths of $X=X(G,\ell)$ are positive integer multiples of one real number $u$, then
\[
c(X)=c_0(X)=c\bigl(G^{(6)}\bigr).
\]
The same equality $c(X)=c_0(X)$ holds whenever the distances between the vertices of $G$ are commensurable.
\end{theorem}

So Problem~1 has no answer with rational lengths. The theorem also shows that $c(G^{(6k)})$ does not depend on $k\ge1$, since all these graphs describe the same
metric space up to scale. Jackson, Olsen, Sweatt, Trang and Yuan \cite[Theorem~4.6]{jackson} showed that the cop number of
the graph with every edge divided into $k$ edges is eventually constant in $k$. Their graphs are simple. When the graph
obtained from $X$ by dividing each edge $e$ into $m_e$ edges of unit length is simple, Theorem~\ref{thm:rational}
gives this constant value along the multiples of $6$ and identifies it with $c(X)$.

The second result covers all lengths on graphs of small treewidth. Joret, Kami\'nski and Theis \cite{jkt} proved
that $c(G)\le\mathrm{tw}(G)/2+1$ for graphs. With Mohar's guarding of isometric paths in place of the graph
argument's guarding, the bound $\max(2,\lceil(\mathrm{tw}+1)/2\rceil)$ holds on metric graphs for exact capture.
The $2$ is needed: a pair of parallel edges is a cycle of treewidth one.

\begin{theorem}\label{thm:tw}
For every metric graph $X=X(G,\ell)$,
\[
c_0(X)\le\max\Bigl(2,\Bigl\lceil\frac{\mathrm{tw}(G)+1}{2}\Bigr\rceil\Bigr).
\]
In particular, if $\mathrm{tw}(G)\le3$ then $c(X)=c_0(X)$, and this common value is $1$ if $G$ is a tree and $2$
otherwise.
\end{theorem}

Graphs of treewidth at most three include all series-parallel graphs and all graphs on at most four vertices, and
for them Problem~1 has no answer with any lengths. The third result is about complete graphs.

\begin{theorem}\label{thm:kn}
\begin{enumerate}
\item[(a)] Every metric graph whose underlying graph has at most eight vertices has $c_0(X)\le3$, and $c_0(X)\le2$ if
it has at most five vertices. In particular $c_0(X)-c(X)\le1$ for all such metric graphs.
\item[(b)] Number the vertices of $K_7$ by $\mathbb Z/7$ and give the edge $ij$ length $100$, $102$ or $101$
according as $i-j\equiv\pm1$, $\pm2$ or $\pm3$. The resulting metric graph has $c(X)=c_0(X)=3$. The same holds
for every weighting $\ell$ of $K_7$ such that, for some $\lambda>0$, each $\ell(ij)/\lambda$ differs from the
length given to $ij$ above by less than $1/10$.
\item[(c)] Let $M(n)$ and $M_0(n)$ be the maxima of $c$ and of $c_0$ over metric graphs $X(K_n,\ell)$. Then
$M(n)=M_0(n)=2$ for $3\le n\le5$, $M(n)=M_0(n)=3$ for $n=7,8$, $2\le M(6)\le M_0(6)\le3$, and $M(n)\ge3$ for
all $n\ge7$.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.7]
\foreach \i in {0,...,6} \coordinate (v\i) at ({90-360*\i/7}:1.3);
\foreach \i in {0,...,6} {
  \pgfmathtruncatemacro{\a}{mod(\i+1,7)} \pgfmathtruncatemacro{\b}{mod(\i+2,7)} \pgfmathtruncatemacro{\c}{mod(\i+3,7)}
  \draw[line width=1.6pt,black!80] (v\i) -- (v\a);
  \draw[line width=0.5pt,dashed,black!60] (v\i) -- (v\b);
  \draw[line width=1pt,black!45] (v\i) -- (v\c);
}
\foreach \i in {0,...,6} \node[circle,draw,fill=white,inner sep=1.5pt] at (v\i) {\scriptsize$\i$};
\begin{scope}[xshift=3.1cm,yshift=0.4cm]
\draw[line width=1.6pt,black!80] (0,0.6) -- (0.6,0.6) node[right,text=black] {\small $i-j\equiv\pm1$: length $100$};
\draw[line width=1pt,black!45] (0,0) -- (0.6,0) node[right,text=black] {\small $i-j\equiv\pm3$: length $101$};
\draw[line width=0.5pt,dashed,black!60] (0,-0.6) -- (0.6,-0.6) node[right,text=black] {\small $i-j\equiv\pm2$: length $102$};
\end{scope}
\end{tikzpicture}
\caption{The weighting of $K_7$ in Theorem~\ref{thm:kn}(b). Two cops cannot even come arbitrarily close to the
robber, although with all lengths equal two cops catch him.}
\label{fig:k7}
\end{figure}

Figure~\ref{fig:k7} shows the weighting of part (b). With all lengths of $K_7$ equal, two cops suffice, so in part
(b) the unequal lengths do the work. Three distinct
values are enough, and their ratio can be made as close to $1$ as we like by increasing the base value $100$.

The rest of the paper is organised as follows. Section~\ref{sec:tools} fixes conventions and proves the tools
shared by all three theorems: how a continuous pursuit becomes a strategy in Mohar's game, trees, cycles, redundant
edges, stationary cops and a ``tail'' cop that stops the robber from oscillating. Sections~\ref{sec:rational},
\ref{sec:tw} and~\ref{sec:kn} prove Theorems~\ref{thm:rational}, \ref{thm:tw} and~\ref{thm:kn}. Section~\ref{sec:open}
lists what remains open, and Section~\ref{sec:verify} says what has been checked by machine.

\section{Conventions and tools}\label{sec:tools}

Throughout, $G$ is a finite connected multigraph, loops allowed, with at least one vertex, and $\ell$ assigns a
positive length to each edge. In $X=X(G,\ell)$ every point is a vertex or lies inside an edge, and $d$ is the
shortest-path metric. We use Mohar's rules \cite[Section~3]{mohar}: the robber chooses the starting positions of everyone and the step
lengths $\tau(1),\tau(2),\dots$. A \emph{configuration} is the list of positions of the robber and the cops at the
end of a step. Multiplying all lengths by $\lambda>0$ changes neither number, since the robber's step lengths can be
multiplied by $\lambda$ too.

\subsection{Continuous pursuit}

A \emph{robber path} is any $1$-Lipschitz path $\rho\colon[0,\infty)\to X$. A play gives one: fix, for each pair of
points $x,y$ of $X$, a shortest path from $x$ to $y$; given step ends $r_0,r_1,\dots$ and
$T_n=\tau(1)+\dots+\tau(n)$, the \emph{interpolated robber} moves during $[T_{n-1},T_n]$ at unit speed along the
fixed shortest path from $r_{n-1}$ to $r_n$ and then waits at $r_n$, so that $\rho(T_n)=r_n$.

A \emph{pursuit plan} for a cop assigns to every robber path $\rho$ starting at the robber's position a
$1$-Lipschitz path $\gamma\colon[0,\infty)\to X$ starting at the cop's position, such that $\gamma$ on $[0,t]$
depends only on $\rho$ on $[0,t]$. The plan \emph{meets} the robber at time $t$ if $\gamma(t)=\rho(t)$. We say that
$k$ cops \emph{meet the robber in bounded time} on $X$ if there is a time $T$ such that from every starting
configuration they have plans for which, for every robber path, one of them meets the robber before $T$. Let
$c_b(X)$ be the least such $k$. Since a robber path completes each passage through an edge in time at least the
edge's length, on a bounded time interval it passes through only finitely many edges.

\subsection{Strategies}

Mohar's formal definition \cite[Section~3]{mohar} uses strategies that depend only on the current configuration and
step length, and defines winning through the values $\mathrm{Val}_C$ and $\mathrm{Val}_R$ of the game. The
strategies in our proofs use the history of the play. The next two lemmas show that every bound proved below holds
for his definition.

\begin{lemma}\label{lem:interp}
$c(X)\le c_0(X)\le c_b(X)$. More precisely, $c_b(X)$ cops catch the robber with a strategy that depends only on the
current configuration and step length.
\end{lemma}

\begin{proof}
Let $k=c_b(X)$. For a configuration $x$ let $T^*(x)$ be the infimum, over all plans of $k$ cops starting from
$x$, of the supremum over robber paths of the first meeting time; so $T^*(x)\le T$. First, plans applied to the interpolated robber give legal moves: at the end of step $n$ each cop moves to
$\gamma(T_n)$, which is within $\tau(n)$ of $\gamma(T_{n-1})$ and is known once $r_n$ is announced. A cop whose plan
meets the robber during step $n$ can follow $\rho$ for the rest of the step and catch him at $r_n$.

Now suppose the robber, in configuration $x$ with the cops at $c$, announces $r'$ with step length $t$, and no cop
can reach $r'$ within $t$. Take plans from $x$ whose meeting times are all at most $T^*(x)+t/4$. They do not meet the robber during this step,
since a cop who met him could follow him to $r'$. Their positions $c''$ at the end of the step are legal, and from
$(r',c'')$ their continuations, applied to the robber paths that continue the path so far, meet the robber within $T^*(x)+t/4-t$. So $T^*(r',c'')\le T^*(x)-3t/4$. The
positional strategy is: catch the robber if some cop can reach $r'$; otherwise choose a legal reply $c'$ with
$T^*(r',c')$ within $t/4$ of the infimum over legal replies. Along a play without capture $T^*$ then falls by at
least $t/2$ at every step, which is impossible since $T^*\ge0$ and the step lengths have infinite sum. So for every agility $\tau$ and robber strategy $s$ the play ends in a capture, and $v_\tau(s,q)=0$ for this cop
strategy $q$. Hence Mohar's value $\mathrm{Val}_C=\sup_\tau\sup_s\inf_q v_\tau(s,q)$ is $0$, the cops win, and they
catch the robber, so $c(X)\le c_0(X)\le k$.
\end{proof}

For lower bounds we use the following notion. A \emph{safe set} for $k$ cops, with step length $h$ and margin
$\delta>0$, is a nonempty set $W$ of configurations in which the robber is at distance at least $\delta$ from every
cop, such that from every configuration in $W$ the robber has a move of length at most $h$ after which every legal
reply of the cops leads to a configuration in $W$.

\begin{lemma}\label{lem:safe}
If $X$ has a safe set for $k$ cops, then $c(X)>k$. If a robber strategy with memory, with constant step length $h$,
keeps the robber at distance at least $\delta$ from every cop against all plays of $k$ cops, then the configurations
it reaches form a safe set.
\end{lemma}

\begin{proof}
For the first claim, the robber starts in $W$, takes all steps of length $h$, and in each configuration of $W$ makes
a move of the kind required. This strategy $s$ depends only on the configuration. For the constant agility $\tau\equiv h$ and every cop
strategy $q$ the value $v_\tau(s,q)$ is at least $\delta$, so $\mathrm{Val}_C=\sup_\tau\sup_s\inf_q v_\tau(s,q)\ge\delta>0$
and $k$ cops do not win in Mohar's sense. For the second
claim, let $W$ be the set of configurations reached in some play. For each $x\in W$ choose a play reaching $x$ and
the robber's move after it. Every legal reply of the cops to that move gives a configuration reached by the extended
play, so it lies in $W$, and all configurations of $W$ have margin $\delta$.
\end{proof}

Every lower bound below is proved by a robber strategy as in the second claim of Lemma~\ref{lem:safe}, and every
upper bound by cops who meet the robber in bounded time.

A vertex $z$ is \emph{protected} by a cop on a time interval if $d(\gamma(t),z)\le d(\rho(t),z)$ throughout. If
$\rho(t)=z$ at such a time, then $\gamma(t)=z$ and the cop meets the robber. Moving straight to $z$ along a
shortest path at unit speed, and then waiting there, keeps $z$ protected, because the left side then falls at unit
speed and the right side falls at most that fast.

\subsection{Trees and cycles}

A \emph{metric tree} is the metric graph of a tree, here allowed to be infinite and locally finite. Any two of its
points are joined by a unique arc $[x,y]$, which is the shortest path, and every path from $x$ to $y$ passes through
every point of $[x,y]$.

\begin{lemma}\label{lem:tree}
Let $T$ be a metric tree, $o\in T$ and $t_0\ge0$, and let the robber move along a $1$-Lipschitz path $\rho$ in $T$.
A cop at $o$ at time $t_0$ has a plan such that, as long as it has not met the robber, $d(o,\rho(t))>t-t_0$ and the
cop is the point of $[o,\rho(t)]$ at distance $t-t_0$ from $o$. In particular one cop catches the robber on a finite
metric tree.
\end{lemma}

\begin{proof}
If $\rho(t_0)=o$ the cop has met him. Otherwise let $t^*$ be the first time $t\ge t_0$ with
$d(o,\rho(t))\le t-t_0$, or $t^*=\infty$, and for $t_0\le t<t^*$ let $\gamma(t)$ be the point of $[o,\rho(t)]$ at
distance $t-t_0$ from $o$. Take $t_0\le s<t<t^*$ and suppose $\gamma(s)\notin[o,\rho(t)]$. The arcs $[o,\rho(s)]$
and $[o,\rho(t)]$ share an initial arc $[o,m]$ with $d(o,m)<s-t_0$, and $m$ lies on $[\rho(s),\rho(t)]$. So
$\rho(u)=m$ for some $u\in[s,t]$, and then $d(o,\rho(u))<s-t_0\le u-t_0$, which contradicts $u<t^*$. Hence
$\gamma(s)$ and $\gamma(t)$ lie on one arc from $o$, at distance $t-s$, and $\gamma$ is $1$-Lipschitz. If
$t^*<\infty$ then $d(\gamma(t),\rho(t))=d(o,\rho(t))-(t-t_0)\to0$ as $t\to t^*$, so $\gamma$ extends continuously
with $\gamma(t^*)=\rho(t^*)$. On a finite tree $d(o,\rho(t))$ is at most the diameter $\Delta$ of $T$, so
$t^*\le t_0+\Delta$. Taking $t_0=0$ and $o$ the cop's starting point, one cop meets the robber within time $\Delta$,
and Lemma~\ref{lem:interp} applies.
\end{proof}

\begin{lemma}\label{lem:cycle}
If $X$ contains a cycle, then $c(X)\ge2$.
\end{lemma}

\begin{proof}
Let $C$ be a shortest cycle, of length $6h$. It is isometric in $X$: a path between two points of $C$ shorter than
the shorter arc of $C$ between them would form, with that arc, a closed walk of length less than $6h$ containing a
cycle. Mark six points $s_0,\dots,s_5$ on $C$ at spacing $h$, indices modulo $6$. The robber starts at $s_0$ with the cop at $s_3$. He takes every step of length $h$ and always moves from $s_i$
to $s_{i-1}$ or $s_{i+1}$. We show
that he can keep $d(\text{cop},\text{robber})\ge h/2$ at the end of every step. Suppose this holds with the robber
at $s_i$ and the cop at $z$. If both $d(z,s_{i-1})$ and $d(z,s_{i+1})$ were less than $3h/2$, the shortest paths
from $z$ to these points would avoid $s_i$, since a path through $s_i$ has length at least $h/2+h$. Together they
give a path from $s_{i-1}$ to $s_{i+1}$ of length less than $3h$ avoiding $s_i$, and with the arc
$s_{i-1}s_is_{i+1}$ of $C$ it contains a cycle through $s_i$ of length less than $5h$, which is impossible. So
some neighbour $s_{i\pm1}$ has $d(z,s_{i\pm1})\ge3h/2$. After the robber moves there the cop moves at most $h$, so
the distance stays at least $h/2$, and Lemma~\ref{lem:safe} applies.
\end{proof}

\subsection{Redundant edges and pendant trees}

Say that $Y$ \emph{extends} $X$ if $Y$ is obtained from $X$ by adding a new edge of length at least the distance
in $X$ between its ends (a loop counts, with distance $0$), or by attaching a finite metric tree at one point.

\begin{lemma}\label{lem:extend}
Let $Y$ extend $X$. Then $X$ is isometrically embedded in $Y$, and:
\begin{enumerate}
\item[(i)] if $X$ has a safe set for $k$ cops, so has $Y$;
\item[(ii)] $c_b(X)\le c_b(Y)$ and $c_b(Y)\le\max(2,c_b(X))$.
\end{enumerate}
Say that $X$ is \emph{settled} if $c_b(X)=1$, or if $X$ has a safe set for $c_b(X)-1$ cops; then
$c(X)=c_0(X)=c_b(X)$ by Lemmas~\ref{lem:interp} and~\ref{lem:safe}. If $X$ is settled, so is $Y$.
\end{lemma}

\begin{proof}
Define $\pi\colon Y\to X$ as the identity on $X$. On an attached tree let $\pi$ be the point of attachment. On a
new edge of length $L$ between $a$ and $b$, with $D=d_X(a,b)\le L$, send the point at arclength $s$ from $a$ along the
new edge to the point at arclength $sD/L$ from $a$ along a fixed shortest path from $a$ to $b$ in $X$. Then $\pi$ does not increase
the length of any path, so it is $1$-Lipschitz, and replacing any path in $Y$ between points of $X$ by its image
shows that $X$ is isometric in $Y$.

For (i), let $W$ be a safe set in $X$ and let $W_Y$ be the set of configurations in $Y$ with the robber at
$r\in X$ and the cops at points $c_i$ with $(r,\pi(c_1),\dots,\pi(c_k))\in W$. It contains $W$. From such a
configuration the robber makes the move that $W$ prescribes for the projected cops. Every legal reply $c_i'$ in $Y$
projects to a legal reply $\pi(c_i')$ in $X$, because $\pi$ is $1$-Lipschitz, so the new configuration lies in
$W_Y$, and $d_Y(r,c_i)\ge d_X(r,\pi(c_i))\ge\delta$. This is the projection argument of
\cite[Lemma~1]{imw} for $1$-Lipschitz retracts.

For the first bound in (ii), cops starting in $X$ follow the projections $\pi\circ\gamma$ of plans that meet the
robber in bounded time on $Y$. A robber path in $X$ is a robber path in $Y$, since $X$ is isometric in $Y$. The
projections are $1$-Lipschitz paths in $X$, and since $\pi$ is the identity on $X$, a
meeting of $\gamma$ with the robber is a meeting of $\pi\circ\gamma$.

For the second, let $k=c_b(X)$ and use $\max(2,k)$ cops. First all cops move into $X$, within the diameter of
$Y$. Then $k$ of them follow plans of $X$ that meet the projected robber $\pi\circ\rho$, a robber path in $X$,
within a bounded time. When a cop meets $\pi\circ\rho$, either he meets the robber or the robber is off $X$.
From then on this cop, the \emph{shadow}, follows $\pi\circ\rho$, as Mohar's cops follow the shadow of the robber
on a retract \cite[after Lemma~11]{mohar}. If $\rho$ ever enters $X$ the shadow meets him, so the robber stays in
the new edge or in the attached tree minus its root. A second cop goes to $a$ and then runs along the new edge
towards $b$ at unit speed. The robber cannot pass him without meeting him and cannot leave the edge, so by
continuity the runner meets him within time $L$ of starting. On an attached tree the second cop goes to the root
and applies Lemma~\ref{lem:tree} inside the tree. Every stage takes a bounded time.

For the last claim let $k=c_b(X)$. If $k\ge2$, then $Y$ has a safe set for $k-1$ cops by (i), and $c_b(Y)\le k$ by
(ii), so $c_b(Y)=k$ by Lemmas~\ref{lem:interp} and~\ref{lem:safe}. If $k=1$, then $X$ is a tree, since a cycle
would give $c(X)\ge2$ by Lemma~\ref{lem:cycle}. Then either $Y$ is a tree and $c_b(Y)=1$ by Lemma~\ref{lem:tree},
or $Y$ has a cycle, a safe set for one cop by the proof of Lemma~\ref{lem:cycle}, and $c_b(Y)\le2$ by (ii).
\end{proof}

An edge is \emph{tight} if its length equals the distance between its ends. A shortest path between two vertices
uses only tight edges, so deleting all loops and all edges that are not tight, and all but one edge between each
pair of vertices, leaves a simple graph $X'$ with the same vertex distances, in which every edge is tight. Then $X$
is obtained from $X'$ by repeated extensions. Adding to $X'$ an edge of length $d(u,v)$ for every non-adjacent pair
$u,v$ is also a repeated extension, and it gives the metric graph of $K_n$, $n=|V(G)|$, with $\ell(uv)=d(u,v)$ for
all pairs. We call it the \emph{metric completion} $X^*$ of $X$. By Lemma~\ref{lem:extend},
\begin{equation}\label{eq:completion}
c_b(X)\le\max\bigl(2,c_b(X')\bigr),\qquad c_b(X')\le c_b(X^*).
\end{equation}

\subsection{Stationary cops and the tail}

In this subsection $G$ is simple with at least one edge, and $\rho$ is a robber path. Let the robber be at a vertex $v$ and then move into an edge $vu$.
Until he next reaches a vertex he is on an \emph{excursion} from $v$; it is a \emph{traversal} $v\to u$ if he
reaches $u$, and otherwise he returns to $v$. On a bounded time interval there are finitely many traversals, and
the vertices at which successive traversals end form a walk $w_0,w_1,w_2,\dots$ in $G$ with $w_{i+1}\ne w_i$. An
\emph{immediate reversal} is an index $i$ with $w_{i+1}=w_{i-1}$.

\begin{lemma}[stationary cop]\label{lem:stationary}
A cop standing at a vertex $p$ at time $t_1$ has a plan that meets the robber whenever he makes a traversal
$v\to u$ that starts after $t_1$ and has $d(p,u)\le\ell(vu)$.
\end{lemma}

\begin{proof}
For each such ordered pair $(v,u)$ fix a unit-speed shortest path $\sigma_u$ from $p$ to $u$, stopped at $u$.
While the robber is on an excursion from $v$ into $vu$ that started after $t_1$, at arclength $x$ from $v$ along
$vu$, and
$(v,u)$ is such a pair, the cop stands at $\sigma_u(x)$. At all other times he stands at $p$. Each such excursion starts with $x=0$ and the cop at $p$, so the plan is continuous, and it is $1$-Lipschitz because $x$ changes at speed at most $1$. If the robber
completes the traversal, then $x=\ell(vu)\ge d(p,u)$ and the cop is at $u$, where he meets the robber. After a
meeting the cop follows $\rho$.
\end{proof}

\begin{lemma}[tail]\label{lem:tail}
Let $\Delta$ be the diameter of $X$, and $\ell_{\max}$, $\ell_{\min}$ the largest and smallest edge lengths. One
cop has a plan such that, for every robber path that he has not met by time $t$, the robber has completed
more than $(t-\Delta-2\ell_{\max})/\ell_{\max}$ traversals by time $t$, and every set of pairwise disjoint
immediate reversals among them has fewer than $N=(\Delta+2\ell_{\max})/(2\ell_{\min})$ members.
\end{lemma}

\begin{proof}
Gaven\v{c}iak et al.\ use a cop with the same purpose, the \emph{tracker}, for graphs \cite[proof of
Lemma~7.1]{gav}. Let $\tilde X$ be the universal cover of the graph $X$ with each edge given the length of its image. It is a
metric tree \cite[Lemma~1A.3 and the discussion after Proposition~1A.2]{hatcher}, and the covering map $p\colon\tilde X\to X$ preserves the lengths of paths,
so it is $1$-Lipschitz. Let the cop start at $c$ at time $0$, choose $\tilde o$ over $c$, and lift a shortest path
from $c$ to $\rho(0)$ starting at $\tilde o$. Its end $\tilde\rho(0)$ lies over $\rho(0)$ and
$d(\tilde o,\tilde\rho(0))\le\Delta$, the diameter of $X$. Let $\tilde\rho$ be the lift of $\rho$ from
$\tilde\rho(0)$ \cite[Proposition~1.30]{hatcher}; it is $1$-Lipschitz. The cop plays the plan of
Lemma~\ref{lem:tree} in $\tilde X$ from $\tilde o$ at time $0$ and projects it by $p$. A meeting upstairs is a
meeting downstairs, so $d(\tilde o,\tilde\rho(t))>t$ at every time $t$ before the first meeting.

Let $e_1,\dots,e_m$ be the edges of the traversals completed by time $t$. The lift of an excursion that returns
to its start returns to its start, so the lifted robber passes in order through the vertices of the lift of the
walk $e_1\cdots e_m$, except for a first and a last partial edge. Hence
\[
t<d(\tilde o,\tilde\rho(t))\le\Delta+2\ell_{\max}+\Lambda,
\]
where $\Lambda$ is the length of any walk in $\tilde X$ between the lifted ends of $e_1\cdots e_m$. If
$e_{i+1}$ reverses $e_i$, the lifted walk returns to its earlier vertex, and the two steps can be cut out. Doing
this for a set $P$ of pairwise disjoint immediate reversals gives
$\Lambda\le\sum_i\ell(e_i)-2\ell_{\min}|P|$. The traversals take disjoint time intervals of lengths at least
$\ell(e_i)$, so $\sum_i\ell(e_i)\le t$ and $|P|<N$. Since also $\Lambda\le\sum_i\ell(e_i)\le m\ell_{\max}$, we get
$t<\Delta+2\ell_{\max}+m\ell_{\max}$.
\end{proof}

\section{Commensurable lengths}\label{sec:rational}

\subsection{The discrete game}

For a finite connected graph $J$ let $b(J)$ be the least number of cops that win the following game. The robber
chooses all starting vertices. In each round the robber stays or moves to a neighbour, and then each cop stays or
moves to a neighbour. The cops win if a cop shares the robber's vertex at the start or after a cop move.

\begin{lemma}\label{lem:discrete}
$b(J)=c(J)$, the usual cop number. If $b(J)$ cops play on $J$, there is a number $D$ such that they win from every
position within $D$ rounds.
\end{lemma}

\begin{proof}
In the usual game the cops choose their vertices first, then the robber chooses his, and the cops move first
\cite{nw,aigner}. Given a winning strategy for that game, cops in the game above walk to its starting vertices and
then use it from the robber's next position. Conversely, cops who win the game above from every start can use it in
the usual game after staying put in their first move. Since $J$ is finite, label the positions (robber to move)
from which the cops win within $n$ rounds, for $n=0,1,\dots$. The labels stabilise, and from an unlabelled
position the robber can stay unlabelled forever. So if the cops always win, every position is labelled by some
fixed $D$.
\end{proof}

\begin{lemma}\label{lem:shadow}
If $X$ is the metric graph of $J$ with all lengths $1$, then $c(X)\ge c(J)$.
\end{lemma}

\begin{proof}
This is the shadow argument of \cite[Theorem~8]{mohar}. Let $k<c(J)$ and fix a robber strategy for the game of
Lemma~\ref{lem:discrete} that avoids capture by $k$ cops. On $X$ the robber starts everyone at vertices and takes
steps of length $1$. Each cop $c_i$ has a \emph{shadow}, a vertex within $1/2$ of him, initially his own vertex.
The robber plays his discrete strategy against the shadows. After a cop moves, he is within $3/2$ of his old
shadow $s$. Follow a shortest path of length $L$ from $s$ to the cop. If $L\ge1$, the end of its first edge is a
neighbour of $s$ within $L-1\le1/2$ of the cop. If $L<1$, the cop lies on an edge at $s$, and the nearer end of
that edge is $s$ or a neighbour of $s$, within $1/2$ of him. That vertex is the new shadow, a legal discrete move.
The robber never shares a vertex with a shadow, so his distance to every cop is at least $1-1/2$, and
Lemma~\ref{lem:safe} applies.
\end{proof}

\subsection{The lifting lemma}

Let $H$ be a finite connected bipartite multigraph, and let $X$ be its metric graph with every edge of length $3$.
Let $J$ be the graph obtained by dividing each edge of $H$ into three edges, so that $X$ is also the metric graph of
$J$ with unit lengths. Every edge $e$ of $H$ has one end in each colour class.

\begin{lemma}\label{lem:lift}
$c_b(X)\le c(J)$.
\end{lemma}

The idea is to let each discrete position of a cop stand for a whole set of real positions, chosen so that the
discrete strategy can be followed by continuous motion. Write $\cb(z,r)$ for the closed ball of radius $r$ about
$z$. For $0\le r\le3$ and a vertex $z$ of $H$ it consists of the points within distance $r$ of $z$ on the edges at
$z$.

\emph{Colours and coordinates.} A position of the discrete robber is either a vertex $r$ of $H$, or a point of $J$
inside an edge $f$ of $H$, at distance $1$ from one end $r$ of $f$ and $2$ from the other end $s$. In both cases call
the colour class of $r$ \emph{red} and the other class \emph{blue}. Every edge $e$ of $H$ then has a red end $a$ and
a blue end $b$; let $P_e(x)$ be the point of $e$ at distance $x$ from $a$. A vertex of $J$ is a red vertex $a$ of
$H$, a blue vertex $b$, or a point of some edge $e$ at distance $1$ or $2$ from its red end $a$.

\emph{Represented sets.} A discrete position stands for the following real positions, as in
Figure~\ref{fig:sets}.
\begin{itemize}
\item If the discrete robber is at a vertex $r$ of $H$, he stands for the real robber at $r$. A cop at a red vertex
$a$ stands for $\{a\}$. A cop at any other vertex of $J$ on an edge $e$ with blue end $b$, or at $b$ itself, stands
for $\cb(b,3)$.
\item If the discrete robber is inside $f$ at distance $1$ from $r$, he stands for the real robber at $P_f(x)$, for
any $x\in[0,3]$, and the cop sets depend on $x$. A cop at a red vertex $a$ stands for $\cb(a,x)$. A cop on $e$ at
distance $1$ from $a$ stands for $\{P_e(x)\}$. A cop on $e$ at distance $2$ from $a$, or at its blue end $b$, stands
for $\cb(b,3-x)$.
\end{itemize}
A discrete position of the robber and $k$ cops stands for every real configuration in which the robber and each cop
lie in their sets, for one common value of $x$ when the robber is inside an edge.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.35,
  vtx/.style={circle,draw,fill=white,inner sep=1.6pt},
  sub/.style={circle,fill=black,inner sep=1pt}]
\def\x{1.2}
\coordinate (a) at (0,0);
\coordinate (b) at (3,0);
\draw[line width=3.2pt,red!35] (a) -- (\x,0);
\draw[line width=3.2pt,red!35] (a) -- ++(140:\x);
\draw[line width=3.2pt,red!35] (a) -- ++(220:\x);
\draw[line width=3.2pt,blue!30] (b) -- (\x,0);
\draw[line width=3.2pt,blue!30] (b) -- ++(40:{3-\x});
\draw[line width=3.2pt,blue!30] (b) -- ++(-40:{3-\x});
\draw (a) -- (b);
\draw (a) -- ++(140:2.2) (a) -- ++(220:2.2);
\draw (b) -- ++(40:2.2) (b) -- ++(-40:2.2);
\foreach \t in {1,2} \node[sub] at (\t,0) {};
\node[vtx,label=below:$a$] at (a) {};
\node[vtx,label=below:$b$] at (b) {};
\node[circle,fill=black,inner sep=2.2pt,label=above:$P_e(x)$] at (\x,0) {};
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,-0.35) -- (\x,-0.35)
  node[midway,below=4pt] {$x$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (\x,-0.35) -- (3,-0.35)
  node[midway,below=4pt] {$3-x$};
\node[red!70!black] at (-1.25,0) {$\cb(a,x)$};
\node[blue!70!black] at (4.3,0) {$\cb(b,3-x)$};
\end{tikzpicture}
\caption{An edge $e$ of $H$ from its red end $a$ to its blue end $b$, with the two points of $J$ inside it. When the
robber is inside an edge at parameter $x$, a cop at $a$ stands for the red ball, a cop at the first point of $J$
on $e$ stands for the single point $P_e(x)$, and a cop at the second point or at $b$ stands for the blue ball. The
two radii add up to $3$, so the balls cover the edge.}
\label{fig:sets}
\end{figure}

Two facts are used repeatedly: $P_e(x)$ lies in $\cb(a,x)$ and in $\cb(b,3-x)$, and a cop who must stay in a
ball whose radius shrinks at speed at most $1$ can do so by walking to its centre. More precisely, we use the
following \emph{star motion}. A cop in $\cb(z,L(t))$, where $L(t)\le3$ changes at speed at most $1$, walks at unit
speed to $z$, arriving at a time $t_z$ at most $3$ after the start, and then stands on a chosen edge $e$ at $z$ at
distance $\min(t-t_z,L(t))$ from $z$. This is $1$-Lipschitz, stays in the ball, and from time $6$ after the start it
is the point of $e$ at distance $L(t)$ from $z$. A cop who only needs to reach $z$ stops there.

\begin{proof}[Proof of Lemma~\ref{lem:lift}]
Let $k=c(J)$. By Lemma~\ref{lem:discrete} every discrete position of $k$ cops and the robber is won by the cops
within some number of rounds. Call the least such number its rank. We prove by induction on $n$: if a discrete
position has rank at most $n$, then from every real configuration it stands for, the cops have plans that meet the
robber within time $6n$, for every robber path.

\emph{Rank $0$.} A cop shares the robber's vertex. If that is a vertex $r$ of $H$, the cop's set is $\{r\}$. If it
is the point of $f$ at distance $1$ from $r$, the cop's set is $\{P_f(x)\}$, the robber's own position.

\emph{Rank $n\ge1$.} For each possible move of the discrete robber fix a reply of the cops that leads to rank at
most $n-1$. The cops move independently, so we treat one cop at a time. The phase starts at time $t_0$.

\emph{Case A: the discrete robber is at a vertex $r$.} The real robber is at $r$. Let $x(t)=d(r,\rho(t))$, which is
$1$-Lipschitz. The phase stops at the first time $x(t)=3$, when the robber reaches a neighbour of $r$, or at time
$t_0+6$, whichever comes first. Until then the robber is at $r$ or inside an edge $f$ at $r$, at $P_f(x)$. At the
stop we switch to the reply to the discrete move ``stay at $r$'' if he is at $r$, and to the reply to ``step into
$f$'' if he is inside or at the far end of $f$. In each case we check that the cop is then in his set for that reply.
\begin{itemize}
\item \emph{Cop at a red vertex $a$}, so $a\ne r$. His replies are to stay at $a$ or to step into an edge $e$ at
$a$. If the reply to ``step into $f$'' is to step into $e$, the cop stands at $P_e(x)$ while the robber is in $f$;
otherwise he stands at $a$. This target is $a$ whenever $x=0$, so it moves continuously and at speed at most $1$, and
the cop stands on it from the start. Every reply to ``stay'' has a set containing $a$ (namely $\{a\}$ or a ball
$\cb(b',3)$ with $a$ on it), and the replies to ``step into $f$'' have sets $\cb(a,x)\ni a$ or $\{P_e(x)\}$.
\item \emph{Cop inside $e$, at distance $1$ or $2$ from $a$}, in $\cb(b,3)$. Every reply is at $a$, inside $e$ or
at $b$, and the target $P_e(x(t))$ lies in each of their sets: for ``stay'' these are $\{a\}=\{P_e(0)\}$ and
$\cb(b,3)$, and for ``step into $f$'' they are $\cb(a,x)$, $\{P_e(x)\}$ and $\cb(b,3-x)$. The cop uses the star
motion in $\cb(b,3-x(t))$ along $e$, which reaches the target by time $t_0+6$. If the phase stops earlier, then
$x=3$, the ball is $\{b\}=\{P_e(3)\}$, and the cop is on the target.
\item \emph{Cop at a blue vertex $b$}, in $\cb(b,3)$. His replies are $b$ or a point at distance $1$ from $b$, and
all their sets contain $b$: $\cb(b,3)$ for ``stay'' and $\cb(b,3-x)$ for ``step into $f$''. He walks to $b$ inside
$\cb(b,3-x(t))$.
\end{itemize}

\emph{Case B: the discrete robber is inside $f$ at distance $1$ from $r$.} The real robber is at $P_f(x)$ for some
$x\in[0,3]$; let $x(t)$ be his parameter on $f$. The phase stops when $x(t)\in\{0,3\}$, possibly at once, or at time
$t_0+6$. At the stop we switch to the reply to ``retreat to $r$'' if $x=0$ and to the reply to ``advance'' otherwise.
After an advance the discrete robber is at distance $1$ from $s$, so $s$ becomes red. Translated back to our
colours, the sets for the advance reply are $\cb(a,x)$ for a cop at $a$ or at distance $1$ from $a$, $\{P_e(x)\}$
for a cop at distance $2$ from $a$, and $\cb(b,3-x)$ for a cop at $b$. Throughout the phase each cop stays in his
own set, which is possible by the star motion.
\begin{itemize}
\item \emph{Cop at $a$}, in $\cb(a,x)$: he walks to $a$. His replies are $a$ or distance $1$ from $a$. At $x=0$ he
is at $a$, which lies in every set of the retreat reply, and otherwise both advance sets are $\cb(a,x)$.
\item \emph{Cop at distance $1$ from $a$}, at $P_e(x)$: he stays on it. At $x=0$ he is at $a$, and every retreat
set contains $a$. The advance sets are $\cb(a,x)$ and $\{P_e(x)\}$.
\item \emph{Cop at distance $2$ from $a$}, in $\cb(b,3-x)$. At $x=0$ his ball is $\cb(b,3)$, which is the set of
every possible retreat reply. If the advance reply is at distance $1$ or $2$ from $a$ he moves by the star motion to
$P_e(x)$, which lies in both $\cb(a,x)$ and $\{P_e(x)\}$; if it is at $b$ he walks to $b$. At $x=3$ his ball is
$\{b\}$, and $b$ lies in every advance set.
\item \emph{Cop at $b$}, in $\cb(b,3-x)$. At $x=0$ every retreat set is $\cb(b,3)$. If the advance reply is to
stay, any point of his ball will do. If it is the point at distance $1$ from $b$ on an edge $e'$, its set is
$\{P_{e'}(x)\}$, and he moves by the star motion to that point, which lies on $e'$ at distance $3-x$ from $b$. At
$x=3$ he is at $b=P_{e'}(3)$.
\end{itemize}
In both cases the phase lasts at most $6$, and at its end the real configuration is one that the chosen reply
stands for. That reply has rank at most $n-1$, so by induction the plans continue to a meeting within $6(n-1)$
more. This completes the induction.

Finally, every real configuration is represented. If the real robber is at a vertex $r$, every point lies on an
edge with a blue end $b$, hence in $\cb(b,3)$. If he is at $P_f(x)$ with $0<x<3$, a point of an edge $e$ at
distance $y$ from its red end lies in $\cb(a,x)$ if $y\le x$ and in $\cb(b,3-x)$ otherwise. So with $D$ from
Lemma~\ref{lem:discrete}, $k$ cops meet the robber within time $6D$ from any start.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rational}}

Let $\ell(e)=m_eu$. If $G$ has no edges, $X$ is a point and everything equals $1$. Otherwise divide each edge $e$
into $2m_e$ edges, giving a multigraph $H$. Colour the old vertices red and colour each new path alternately. Since it has even length, its far end is red again, so $H$ is bipartite (a loop becomes an even cycle, and for $m_e=1$ a
pair of parallel edges). Rescale $X$ by $6/u$, so that each edge of $H$ has length $3$. Then $J=G^{(6)}$, and
Lemmas~\ref{lem:shadow}, \ref{lem:interp} and~\ref{lem:lift} give
\[
c\bigl(G^{(6)}\bigr)\le c(X)\le c_0(X)\le c_b(X)\le c\bigl(G^{(6)}\bigr),
\]
and the proof of Lemma~\ref{lem:shadow} gives a safe set for $c(G^{(6)})-1$ cops, so $X$ is settled in the sense of
Lemma~\ref{lem:extend}.
For the second claim, suppose the vertex distances of $X$ are commensurable, and let $X'$ be the graph of tight
edges described before \eqref{eq:completion}. Its edge lengths are vertex distances, hence commensurable, so
$X'$ is settled by the first part. $X$ is obtained from $X'$ by repeated extensions, so $X$ is settled by
Lemma~\ref{lem:extend}, and $c(X)=c_0(X)$. \qed

\begin{remark}
Lemma~\ref{lem:lift} does not apply to unequal lengths: the cop standing for $\{P_e(x)\}$ copies the robber's
parameter on an edge of the same length. Rational approximation alone does not help either, since the bound $6D$
on the time grows with the denominator.
\end{remark}

\section{Small treewidth}\label{sec:tw}

A tree decomposition of $G$ is a tree $T$ with a bag $B_t\subseteq V(G)$ for each node $t$, such that the ends of
every edge lie in a common bag and, for each vertex $v$, the nodes whose bags contain $v$ form a nonempty subtree
$T_v$. Its width is the largest bag size minus one, and $\mathrm{tw}(G)$ is the least width. Loops and parallel
edges do not affect it.

The proof adapts the graph argument of \cite[Proposition~5]{jkt} to metric graphs. The cops walk down a tree
decomposition and keep every vertex of the current bag protected, so that the robber is shut in below it, until he
is trapped on a single edge. A single cop protects two vertices at once by walking along a shortest path between
them and copying the robber's distance from one end. This is Mohar's guarding of an isometric path
\cite[Lemma~11]{mohar}, which we state in the form we use.

\begin{lemma}[guarding a pair]\label{lem:guard}
Let $a,b$ be points of $X$ with $D=d(a,b)$, and let $\sigma$ be a unit-speed shortest path from $a$ to $b$. A cop
at $a$ at time $t_0$ who stands at $\sigma(y(t))$, where
\[
y(t)=\min\bigl(t-t_0,\ D,\ d(a,\rho(t))\bigr),
\]
protects $a$ from time $t_0$ on and protects $b$ from time $t_0+D$ on.
\end{lemma}

In words, the cop walks out from $a$ along the path at full speed, but never gets farther from $a$ than the robber
is, and never past $b$.

\begin{proof}
The function $y$ is $1$-Lipschitz and $y(t_0)=0$, so this is a plan starting at $a$. The cop's distance to $a$ is
$y(t)\le d(a,\rho(t))$. From time $t_0+D$ on, $y(t)=\min(D,d(a,\rho(t)))$, and the cop's distance to $b$ is
$D-y(t)$, which is $0$ if $d(a,\rho(t))\ge D$ and otherwise at most $d(\rho(t),b)$ by the triangle inequality.
\end{proof}

A cop who protects $a$ and $b$ can switch to protecting $a$ and a new vertex $b'$ without ever leaving $a$
unprotected: he walks straight to $a$, which keeps $a$ protected, and then starts the plan of
Lemma~\ref{lem:guard} for $a$ and $b'$. A free cop can start a new pair from anywhere by walking to one of its
vertices first. When every vertex of a set $S$ is protected, the robber stays in one component of $X\setminus S$.

\begin{proof}[Proof of Theorem~\ref{thm:tw}]
Let $k=\max(2,\lceil(\mathrm{tw}+1)/2\rceil)$, so every bag of a decomposition of width $\mathrm{tw}$ has at most
$2k$ vertices. By \eqref{eq:completion}, and since $k\ge2$ and deleting edges does not increase treewidth, we may
assume that $G$ is simple. Each cop has two \emph{slots}, each protecting one vertex. Root $T$ at a node $t_0$.

We first record a separation property. For a node $t\ne t_0$ with parent $t'$, let $U_t$ be the union of the bags
in the subtree below $t$ (including $t$), and $S_t=B_t\cap B_{t'}$. Then every edge of $G$ with one end in
$U_t\setminus S_t$ has its other end in $U_t$. Indeed, let $uw$ be an edge with $u\in U_t\setminus S_t$. Some bag
contains both ends. If it lies below $t$, then $w\in U_t$. Otherwise $T_u$ meets the subtree below $t$ and a node
outside it, so it contains $t$ and $t'$, and $u\in S_t$, a contradiction. Also, if $C\subseteq U_t\setminus B_t$
spans a connected subgraph of $G$, all of $C$ lies in $U_{t''}$ for a single child $t''$ of $t$: each $T_u$ with
$u\in C$ avoids $t$ and lies below it, so it lies below one child, and adjacent vertices of $C$ share a bag.

We maintain the following at a node $t$: every vertex of $B_t$ is protected, and the robber is in a component $K$ of
$X\setminus B_t$ whose vertices lie in $U_t\setminus B_t$ (at the root, $U_{t_0}=V(G)$).

To start, the cops cover $B_{t_0}$ with pairs and possibly one single vertex, and set up their guards with
Lemma~\ref{lem:guard}. This takes a bounded time, after which the invariant holds at $t_0$ for the component the
robber is in.

At a node $t$ there are two cases.

\emph{The component $K$ is an open edge $uv$ with $u,v\in B_t$.} The robber can only leave it through $u$ or $v$.
If different cops protect $u$ and $v$, each walks straight to his vertex, keeping it protected. If one cop protects
both, a second cop, which exists since $k\ge2$, walks to $u$ and waits there, and then the first walks to $v$. With
cops standing at $u$ and $v$, the cop at $u$ runs along the edge to $v$. The robber cannot pass him, so they meet
within time $\ell(uv)$.

\emph{The component $K$ contains a vertex.} Its vertices span a connected subgraph of $G$ in $U_t\setminus B_t$,
so they lie in $U_{t''}$ for one child $t''$. Let $S=S_{t''}=B_t\cap B_{t''}$. The cops keep protecting $S$: a cop
with both slots in $S$ keeps his pair, and a cop with one slot in $S$ keeps that vertex protected while switching
his other slot. All other slots are released, and the vertices of $B_{t''}\setminus S$ are assigned to the free
slots, which number $2k-|S|\ge|B_{t''}|-|S|$. While the new guards are set up, $S$ stays protected, so the robber
stays in the component of $X\setminus S$ containing $K$. By the separation property its vertices lie in
$U_{t''}\setminus S$. When the new guards are in place, all of $B_{t''}$ is protected and the robber is in a
component $K'$ of $X\setminus B_{t''}$ whose vertices lie in $U_{t''}\setminus B_{t''}$, which is the invariant at
$t''$.

Each step down the tree takes a bounded time. At a leaf $t$, $U_t=B_t$, so $K$ contains no vertex and the first
case applies. Every waiting and walking time above is at most the diameter of $X$ plus the length of a
shortest path between two vertices, and the tree has finitely many nodes, so the cops meet the robber within a
bounded time. So $c_b(X)\le k$, and $c_0(X)\le k$ by Lemma~\ref{lem:interp}. If $\mathrm{tw}(G)\le3$ then $k=2$. If $G$ is a tree, $c(X)=c_0(X)=1$ by Lemma~\ref{lem:tree}.
Otherwise $X$ contains a cycle, and Lemma~\ref{lem:cycle} gives $2\le c(X)\le c_0(X)\le2$.
\end{proof}

\section{Complete graphs}\label{sec:kn}

\subsection{The upper bound on at most eight vertices}

The route is as follows. A cop standing at a vertex $p$ makes some traversals fatal, namely those into a vertex
that is no farther from $p$ than from the robber's starting point. The tail of Lemma~\ref{lem:tail} forces the
robber to keep traversing without turning straight back. On at most eight vertices two well-chosen stationary cops
leave no infinite walk that obeys both constraints, so the robber is caught.

Let $X^*$ be a metric graph on $K_n$ in which every edge is tight, so that $\ell(uv)=d(u,v)$. A cop standing at $p$
\emph{blocks} the step $v\to u$ if $u=p$ or $d(p,u)\le d(v,u)$. By Lemma~\ref{lem:stationary} he then meets the
robber on any traversal $v\to u$.

Fix a total order on the edges of $K_n$ that refines the order by length. Every vertex $u$ \emph{selects} the other
end $\mathrm{sel}(u)$ of the first edge at $u$ in this order, and more generally, for a set $S$ of at least two
vertices and $u\in S$, $\mathrm{sel}_S(u)$ is the vertex of $S\setminus\{u\}$ joined to $u$ by the first edge. A cop
at $p\in S$ blocks every step $v\to u$ with $v,u\in S$ and $u\in E_S(p)=\{p\}\cup\mathrm{sel}_S^{-1}(p)$, since
then $d(p,u)\le d(v,u)$.

\begin{lemma}\label{lem:select}
Let $|S|\ge2$. If no vertex is selected twice within $S$, then $\mathrm{sel}_S$ is an involution without fixed
points, so $|S|$ is even. Otherwise some $p$ has $|E_S(p)|\ge3$. In particular, if $|S|\le5$ some $p$ has
$|S\setminus E_S(p)|\le2$.
\end{lemma}

\begin{proof}
This is the familiar fact that nearest-neighbour graphs with distinct distances have no cycles longer than two
\cite{epy}. Suppose $\mathrm{sel}_S$ is injective but $\mathrm{sel}_S(\mathrm{sel}_S(u))\ne u$ for some $u$. Among such $u$
take one whose selected edge $\{u,v\}$, $v=\mathrm{sel}_S(u)$, comes first in the order. Then $v$ is also such a
vertex, by injectivity, and $\mathrm{sel}_S(v)\ne u$, so the edge selected by $v$ comes strictly before $\{u,v\}$, a
contradiction. A fixed-point-free involution has an even number of points. If some vertex is selected by two
vertices $a\ne b$, then $E_S(\mathrm{sel}_S(a))$ contains $\mathrm{sel}_S(a)$, $a$ and $b$. For $|S|\le5$, either
this happens, or $|S|\in\{2,4\}$ and any $p$ has $E_S(p)\supseteq\{p,\mathrm{sel}_S(p)\}$.
\end{proof}

\begin{proposition}\label{prop:walks}
For every metric graph on $K_n$ with tight edges and $n\le8$ there are vertices $p,q$ such that every infinite walk
$w_0,w_1,\dots$ with $w_{i+1}\ne w_i$ and $w_{i+2}\ne w_i$ for all $i$ has a step blocked by a cop at $p$ or at
$q$. For $n\le5$ one vertex $p$ suffices.
\end{proposition}

\begin{proof}
Such a walk has three distinct consecutive vertices, so it cannot stay in a set of at most two vertices from some
point on. This settles $n\le2$. For $3\le n\le5$ take $p$ from Lemma~\ref{lem:select} with $S=V$: after its first step the walk never enters
$E_V(p)$, so it stays in at most two vertices.

Let $6\le n\le8$. If some vertex is selected twice, take $p$ with $|E_V(p)|\ge3$; otherwise $n$ is even, and if
$n=6$ take any $p$, with $E_V(p)=\{p,\mathrm{sel}(p)\}$. In both cases $S=V\setminus E_V(p)$ has at most five
vertices, and $q$ from Lemma~\ref{lem:select} for $S$ (any $q$ if $|S|\le2$) leaves at most two. After one step the walk stays in $S$,
since every step into $E_V(p)$ is blocked, and after one more it stays in $S\setminus E_S(q)$.

It remains to treat $n=8$ when $\mathrm{sel}$ pairs the vertices into four pairs $\{u,\mathrm{sel}(u)\}$. Fix one
pair $B=\{x,y\}$. Let $p\notin B$ minimise $d(p,x)$, and call its pair $A$. Then let $q\notin A\cup B$ minimise
$d(q,y)$, call its pair $C$, and call the fourth pair $D$. The cops at $p$ and $q$ block all steps into $A=E_V(p)$ and
$C=E_V(q)$, and all steps from $D$ into $B$: for $v\in D$, $d(p,x)\le d(v,x)$ and $d(q,y)\le d(v,y)$. So after its
first step the walk stays in $B\cup D$, and once it is in $D$ it stays there. Either way it eventually stays in one
pair.
\end{proof}

\begin{proposition}\label{prop:upper}
Every metric graph on at most eight vertices has $c_0(X)\le3$, and on at most five vertices $c_0(X)\le2$.
\end{proposition}

\begin{proof}
By \eqref{eq:completion} and Lemma~\ref{lem:interp} it suffices to show $c_b(X^*)\le3$, and $c_b(X^*)\le2$ for
$n\le5$; if $n\le2$, $X^*$ is a point or a single edge, with $c_b=1$. Otherwise take $p,q$ from
Proposition~\ref{prop:walks}. Cops go to $p$ and to $q$ and then follow the plans of Lemma~\ref{lem:stationary}
from time $t_1=\Delta$, by which both have arrived, and one more cop follows the plan of Lemma~\ref{lem:tail} from
the start. For $n\le5$ the cop at $q$ is not needed.

Consider the finite directed graph whose vertices are the ordered pairs $(v,u)$ of distinct vertices, with an arc
$(v,u)\to(u,w)$ whenever $w\ne v$ and no stationary cop that is used blocks $u\to w$. A cycle in it would give an
infinite walk excluded by Proposition~\ref{prop:walks}, so every path in it has fewer than $n^2$ arcs. Suppose that
no cop has met the robber by time $t$, and let $w_0,w_1,\dots,w_m$ be the walk of his traversals completed by then.
At most $t_1/\ell_{\min}+1$ of these traversals start at or before $t_1$; discard them. None of the remaining ones
is blocked. Their immediate reversals contain a pairwise disjoint set of at least half their number, so by
Lemma~\ref{lem:tail} there are fewer than $2N$ of them, and they cut the remaining walk into fewer than $2N+1$ blocks
without immediate reversals. Each block is a path in the directed graph above. Hence
$m<t_1/\ell_{\min}+1+(2N+1)(n^2+1)$, and by Lemma~\ref{lem:tail} $t$ is bounded by a constant. So the cops meet the
robber within a bounded time.
\end{proof}

\subsection{Three cops are needed on \texorpdfstring{$K_7$}{K7}}

For the lower bound the robber runs on a fixed clock and always heads for a vertex that he can reach strictly
before either cop. On $K_7$ with nearly equal lengths, a cop standing at $p$ reaches $u$ before a robber at $v$
roughly when $\ell(pu)<\ell(vu)$, so what matters is how the small differences between lengths are arranged. We
write the lengths as a large base plus an integer rank, and the following condition on the ranks says that a cop
at any vertex $p$ leaves the robber at $v$ two good targets, with enough room to spare when the cop is partway
along an edge. The robber's strategy uses this condition. Let $V$ be a finite set and $r(i,j)=r(j,i)$
integers in $\{0,\dots,5\}$ for distinct $i,j\in V$. For distinct $v,p\in V$ let $U=V\setminus\{v,p\}$ and
$g(u)=r(p,u)-r(v,u)$ for $u\in U$. The \emph{certificate} holds for $(v,p)$ if
\begin{equation}\label{eq:cert}
\begin{gathered}
\#\{u\in U:g(u)>0\}\ge2,\\
\#\{w\in U\setminus\{u\}:g(w)+g(u)>0\}\ge2\quad\text{for every }u\in U\text{ with }g(u)>0.
\end{gathered}
\end{equation}

\begin{proposition}\label{prop:escape}
Let $|V|\ge3$. Suppose the certificate holds for every ordered pair of distinct vertices, and let $X$ be the metric graph on the
complete graph on $V$ with $\ell(ij)=A+r(i,j)+\varepsilon(i,j)$, where $A\ge100$ and $|\varepsilon(i,j)|<1/10$.
Then $c(X)\ge3$.
\end{proposition}

\begin{proof}
All lengths lie in $(A-1/10,A+5+1/10)$, and two edges between distinct vertices are longer than one edge, so every
edge is tight and $d(v,u)=\ell(vu)$ for vertices. The robber takes steps of length $h=1/10$, so the cops' positions
are revealed at the \emph{sample times} $0,h,2h,\dots$, and he keeps a distance at least $\eta=1/10$ from both cops
at every sample time. He moves at unit speed along edges, or waits at vertices, and decides his motion over each
step at its start. By Lemma~\ref{lem:safe} this gives $c(X)\ge3$.

When he reaches a vertex $v$ at time $t$, let $s$ be the last sample time with $s\le t$, let $e=t-s<h$, and let
$z_1,z_2$ be the cops' positions at time $s$. He maintains the invariant
\begin{equation}\label{eq:inv}
d(z_i,v)\ge e+\eta\qquad(i=1,2),
\end{equation}
which holds at the start, when he places himself at a vertex and both cops at another. In words, at the last
sample each cop was farther from $v$ than the time the robber has spent since then, by a margin $\eta$. Call a vertex $u\ne v$
\emph{safe} against $z_i$ if $d(z_i,u)\ge\ell(vu)+e+\eta$.

If both cops are at distance at least $h+\eta$ from $v$, he waits until $s+h$. The cops are then still at least
$\eta$ away, and \eqref{eq:inv} holds at $v$ with $e=0$. Otherwise he goes to a vertex $u$ safe against both cops,
at unit speed, arriving at $t'=t+\ell(vu)$. For every sample time $s'$ in $[t,t']$ the cop $z_i(s')$ has moved at
most $s'-s$ since time $s$, so
\[
d(z_i(s'),u)\ge\ell(vu)+e+\eta-(s'-s)=(t'-s')+\eta.
\]
The robber is within $t'-s'$ of $u$ at that time, so he is at least $\eta$ from the cop, and at the last such sample
this is \eqref{eq:inv} at $u$. It remains to find a safe vertex. Note that $e+\eta<1/5$.

\emph{A cop near $v$.} Say $d(z_1,v)<h+\eta=1/5$. Then $z_1$ lies on an edge $vj$, and every $u\ne j$ is safe
against $z_1$: a path from $z_1$ to $u$ through $v$ has length at least $e+\eta+\ell(vu)$ by \eqref{eq:inv}, and a
path through $j$ has length more than $2(A-1/10)-1/5$, which exceeds $\ell(vu)+1/5$.

\emph{Any cop.} Let $z=z_2$ lie on an edge $pj$ at distance $x$ from its nearer end $p$ (if $z$ is a vertex, $p=z$,
$x=0$ and $j$ is arbitrary). We show that at least two vertices are safe against $z$. Then one of them is also safe
against $z_1$, if $z_1$ is the near cop, and the robber goes there.

If $p=v$, then $x\ge e+\eta$ by \eqref{eq:inv}, and every $u\ne j$ is safe: through $v$ the distance is at least
$x+\ell(vu)$, and through $j$ it is at least $\ell(pj)/2+A-1/10>\ell(vu)+1/5$.

If $p\ne v$, consider $u\in U=V\setminus\{v,p\}$. For $u\ne j$ the route through $j$ is long, as before, and the
route through $p$ has length
\[
x+\ell(pu)\ \ge\ x+A+r(p,u)-\tfrac1{10}\ \ge\ \ell(vu)+\tfrac15+\bigl(x+g(u)-\tfrac25\bigr).
\]
So $u\ne j$ is safe if $x+g(u)\ge2/5$, in particular if $g(u)\ge1$. If $j\in U$, the shortest route to $j$ is along
the edge, of length $\ell(pj)-x$, and the same estimate shows that $j$ is safe if $x\le g(j)-2/5$. By
\eqref{eq:cert} there are two vertices $u\in U$ with $g(u)\ge1$. If neither is $j$, or if $j$ is one of them and
$x\le g(j)-2/5$, both are safe. In the remaining case $g(j)\ge1$ and $x>g(j)-2/5$, and \eqref{eq:cert} gives two
vertices $w\ne j$ in $U$ with $g(w)+g(j)\ge1$, so $x+g(w)>3/5$, and both are safe.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kn}]
Part (a) is Proposition~\ref{prop:upper}, together with Lemmas~\ref{lem:tree} and~\ref{lem:cycle} for the
difference: a tree has $c=c_0=1$, and otherwise $c\ge2$.

For part (b), take $V=\mathbb Z/7$ and $r(i,j)=0,2,1$ according as $i-j\equiv\pm1,\pm2,\pm3$, so that the lengths
are $A+r$ with $A=100$. Rotations and reflections of $\mathbb Z/7$ preserve $r$, so it suffices to check
\eqref{eq:cert} for $v=0$ and $p=1,2,3$. The gaps $g(u)$ for $u=$ the elements of $U$ in increasing order are
\[
p=1:\ (-2,1,0,-1,2),\qquad p=2:\ (0,-1,1,-1,1),\qquad p=3:\ (2,-2,-1,0,1).
\]
Each row has two positive entries, and each positive entry has a positive sum with at least two of the others,
since every row also contains a $0$ and the other positive entry. Proposition~\ref{prop:escape} gives $c(X)\ge3$
for all lengths within $1/10$ of $A+r$ with $A\ge100$, and part (a) gives $c_0(X)\le3$. A common rescaling changes
nothing.

For part (c), every metric $K_n$ with $n\ge3$ contains a cycle, so $M(n)\ge2$, and part (a) gives the upper
bounds for $n\le8$. For $n\ge8$, attach a new vertex to the weighting of $K_{n-1}$ by an edge of length $1$ and join it to every
other vertex $u$ by an edge of length $d(0,u)+2$. Both are extensions, so by Lemma~\ref{lem:extend}(i) the safe set
for two cops carries over. Starting from part (b) this gives $M(n)\ge3$ for $n\ge7$, and $M(8)=M_0(8)=3$ by part (a).
\end{proof}

With all lengths equal, a cop at any vertex $p$ blocks every step, since $d(p,u)\le\ell(vu)$, so one stationary cop
and a tail catch the robber and the metric $K_n$ has $c=c_0=2$ for $n\ge3$. The ranks of part (b) are not the only
ones that work: in the same three-value family the certificate also holds for the ranks $(0,1,2)$, $(1,0,2)$ and
$(2,1,0)$ by cyclic distance, but not for $(0,2,2)$, where the gaps for $v=0$, $p=1$ are $(-2,0,0,0,2)$.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item Problem~1 remains open for lengths that are not commensurable on graphs of treewidth at least four.
Theorems~\ref{thm:rational}, \ref{thm:tw} and~\ref{thm:kn}(a) rule out a gap with commensurable vertex distances,
a gap on graphs of treewidth at most three, and a gap larger than one on at most eight vertices. The obstacle in Lemma~\ref{lem:lift} is that a cop
copying the robber's position on an edge needs an edge of the same length.
\item Is $M(6)$ equal to $2$ or to $3$? The certificate \eqref{eq:cert} cannot hold for all ordered pairs on six
vertices. For $v,p$ with all four other vertices available, it needs two positive and two negative gaps, both for
$(v,p)$ and for $(p,v)$, where every gap changes sign. A gap of least absolute value that is positive for one of
the two orders has no negative partner with a positive sum, so the second condition fails for that order. A
different escape strategy might still work.
\item How fast does $M(n)$ grow? It grows at least like $\sqrt n$. The incidence graph $G_q$ of a projective
plane of order $q$ has $2(q^2+q+1)$ vertices, girth $6$ and minimum degree $q+1$, so $c(G_q)\ge q+1$
\cite{aigner}. With unit lengths, Lemma~\ref{lem:shadow} gives a safe set for $q$ cops, and adding an edge of length
$d(u,v)$ for every non-adjacent pair, then padding as in the proof of Theorem~\ref{thm:kn}(c), carries it to
metric graphs on $K_n$ for every $n\ge2(q^2+q+1)$ by Lemma~\ref{lem:extend}(i). Taking $q$ prime, this gives
$M(n)=\Omega(\sqrt n)$. Mohar's Conjecture~10 \cite{mohar}, that $c_0(X)=O(\sqrt n)$ on $n$ vertices, would make this
sharp up to a constant factor. Is $M_0(n)=O(\sqrt n)$?
\end{enumerate}

\section{Verification}\label{sec:verify}

The continuous game, with its step lengths, strategies and infinite plays, is not formalised. What is formalised
in Lean~4 with Mathlib, in the module \texttt{MetricCops}, are the finite and inequality cores of the proofs, each
stated for arbitrary data:
\begin{itemize}
\item \texttt{two\_stationary\_cops}: Proposition~\ref{prop:walks}, for any symmetric function $d$ on at most eight
points, with selection by a strict tie-break (\texttt{sel\_involutive}, \texttt{excl\_dichotomy},
\texttt{one\_cop} and \texttt{four\_pairs} cover Lemma~\ref{lem:select} and the three cases of the proof, with
\texttt{one\_cop} only the counting step for at most five points);
\item \texttt{k7\_certificate}: condition \eqref{eq:cert} for the ranks of Theorem~\ref{thm:kn}(b), over all $42$
ordered pairs;
\item \texttt{safe\_via\_p}, \texttt{safe\_via\_p'}, \texttt{safe\_via\_j\_far}, \texttt{unsafe\_j\_only\_if},
\texttt{second\_cop\_exit} and \texttt{edge\_is\_shortest}: the inequalities with margins $1/10$, $1/5$ and $2/5$ in
the proof of Proposition~\ref{prop:escape};
\item \texttt{shadow\_lipschitz}, \texttt{guard\_near\_a} and \texttt{guard\_near\_b}: the pointwise inequalities
behind Lemma~\ref{lem:guard}, in any metric space;
\item \texttt{star\_motion\_lipschitz}, \texttt{star\_motion\_inside} and \texttt{star\_motion\_reaches}: the scalar
inequalities behind the star motion of Section~\ref{sec:rational}.
\end{itemize}
The module uses only the standard axioms. A mutation suite plants fourteen false variants of these statements (for
example nine points instead of eight, other rank tables, smaller margins and a strict blocking inequality in place
of $\le$), and each fails to compile.

Two Python programs check the same claims independently, in exact arithmetic. The first, \texttt{k7\_escape.py},
takes the weighting of Theorem~\ref{thm:kn}(b) with $17$ patterns of length errors, the base values $100$ and
$1000$, and three values of the slack $e+\eta$ up to just below $1/5$. It ranges over all cop positions $z$ on all edges that satisfy \eqref{eq:inv} (the set of safe vertices changes
only at finitely many breakpoints, and it evaluates each piece). For these positions it verifies at least two safe
vertices per cop, at least five when $d(z,v)<1/5$, and a vertex safe against both cops whenever
$\min_i d(z_i,v)<1/5$. It samples the error patterns and slacks; the proof covers all of them. The second, \texttt{walks\_check.py}, builds $12{,}000$ random symmetric distance tables on three
to eight points, with many ties, and $6{,}000$ tables of the four-pairs type, chooses $p$ and $q$ as in the proof of
Proposition~\ref{prop:walks}, and finds no admissible infinite walk by a search for cycles; with one cop alone on six
to eight points the same search finds such a walk in $1{,}798$ of $6{,}000$ cases. It also checks that eight is the
limit for two stationary cops: on nine points forming three triangles, with distance $1$ inside a triangle and $2$
across, each of the $45$ placements of two cops leaves a triangle that the robber can circle. Ten planted errors in
these two programs, such as the ranks $(0,2,2)$, length errors up to $1/2$, one cop on six points and a careless choice of $q$ in
the four-pairs case, all make them fail.

\subsection*{A note on the use of AI}
AI tools contributed substantially to this research. The author chose the problem and directed the work, which was
carried out with Claude Opus~5.5 (Anthropic) and Codex with the model gpt-6.3-astra (OpenAI). Codex found the
proofs of all three theorems: the lifting lemma and Theorem~\ref{thm:rational}, the adaptation in Theorem~\ref{thm:tw} of the graph
argument of Joret, Kami\'nski and Theis, using Mohar's guarding lemma, and the selection argument and the $K_7$ weighting of Theorem~\ref{thm:kn}, together with the
tools of Section~\ref{sec:tools}. Claude searched the literature, checked every proof line by line without finding
an error, wrote the Lean formalisation and the programs, and wrote the text. A referee report by Codex on a first
draft found prior work that the draft had missed (now cited in Sections~1, 2, 4 and~5), a gap between the
history-dependent strategies used in the proofs and Mohar's formal definitions, which Claude closed with
Lemmas~\ref{lem:interp} and~\ref{lem:safe}, and the lower bound $M(n)=\Omega(\sqrt n)$ of Section~\ref{sec:open}.

\end{document}